\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Which losses admit small summaries?}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  When can a small weighted sample replace a table for every linear
prediction and every loss in a class? For nonnegative nondecreasing
losses of absolute predictions that vanish at zero, a polynomial
summary exists exactly when doubling the input multiplies the loss
by at most a uniform constant. Without this bound even an arbitrary
binary summary can require one bit per row. For doubling bound
$K>1$, polynomially many rows in dimension $d$ and sufficiently
small fixed relative error, the optimal worst-case sample size is
$d^{1+\max(1,(\log_2 K)/2)}$ up to logarithmic factors.
The lower bound holds even for a strictly increasing loss smooth
away from zero and arbitrarily close in relative error to the
power with exponent $\log_2 K$, at accuracy depending on that proximity. We construct the sample without scanning
the table, using subset moments. For quantum circuit outputs,
a complementary nonadaptive construction gives simultaneous
relative estimates of total variation, support and entropy for
mixtures chosen after preprocessing, even after rare postselection.
Using an imported counting theorem, the preprocessing takes
$2^{O(s/\sqrt{\log s})}$ time up to polynomial factors for
circuits of size $s$ with polynomial-bit rational entries.

\end{abstract}

\section{Which outcomes must we keep?}
Suppose a circuit has a trillion possible outputs. Two devices
might disagree only on one of them. Sampling from either device
could easily miss it. Instead we will select outcomes using their
possible influence on a whole family of comparisons. In doing so
we run into a more basic problem. Even for a table we can read
directly, which losses allow us to discard most rows?

Which statistics of an exponentially large output can be stored in a small table of actual outcomes? For monotone losses of absolute linear predictions, the compression theorem gives an exact growth condition, even against arbitrary binary summaries. A single fixed loss can require the full dimension exponent. We first describe a complementary guarantee using queries that can all run in parallel.

\begin{statementblock}{Theorem}{outputs}{Conditional output laws}

Take a polynomial list of quantum circuits of size at most \(s\) including inputs and readout. Each starts on a basis string, uses bounded arity gates from a constant number of types, measures in the computational basis and computes a success bit and common record by bounded fan-in Boolean gates. Entries agree within a type. A single summary gives relative error \(\epsilon\) simultaneously for

\begin{itemize}
\tightlist
\item
  total variation between any two mixtures of the conditional laws,
\item
  support size, Shannon entropy and every sum \(\sum_i f(p_i)\) of a mixture \(p\) for nonnegative concave \(f\) vanishing at zero and one,
\item
  all Renyi entropies of a mixture for orders from zero to two.
\end{itemize}

This holds with probability at least \(1-\delta\). Gate entries and mixtures may be chosen afterward. Use unitary settings with positive conditioning probabilities. Zero success and equality are detected exactly using the full-record counts. Construction uses polynomial space and

\[ 2^{O(s/\sqrt{\log s})}\operatorname{poly}(s,1/\epsilon,\log(1/\delta))\]

bit operations using the imported counting theorem below. Evaluation costs depend on the representation of the entries and \(f\). There is no inverse success probability factor.

\end{statementblock}

\subsection{Why a second factor of dimension appears}
For a fixed loss, sensitivity measures the largest fraction of
the cost that a row can carry. Musco, Musco, Woodruff and
Yasuda~\cite[Definitions 4.1 and 4.4, Theorems 4.9 and 4.13]{mmwy}
already use polynomial growth, hashing and Lewis weights.
Their total sensitivity bound has dimension exponent
$\max(1,p/2)$ for growth exponent $p$. Uniform doubling is a
form of the same growth condition. Sensitivity sampling as in
Braverman et al.~\cite[Theorem 2.7]{sample} also explains the
dimension factor in a fixed-loss upper bound when the corresponding
query class has low dimension. We need to preserve all losses
at once. We sample from implicit buckets and charge threshold
errors against truncated moments. More surprisingly, even one
fixed loss can force a full extra factor of dimension in the
number of retained rows. One part of a query selects a group.
Tiny changes in the remaining coordinates can then test many
independent entries in that group.

For regular losses, much smaller summaries can exist.
Jambulapati et al.~\cite[Theorems 1.1 and 3.17]{jlls} give
stronger sparsity results with additional hypotheses, including
a bounded range for the Tukey application. Li, Wang and
Woodruff~\cite[Theorem 1.2]{subspace} give bit lower bounds
for particular estimators. We distinguish bits from retained
rows throughout. At the support-only endpoint we apply
Brakensiek, Guruswami and Putterman~\cite[Theorem 1.2]{chain}.

\subsection{Which information matters?}
Weighted counting over polynomial rings has also been developed
by Bhattacharjee~\cite[Theorem 5.3]{weight}. We use the higher
degree allowance in the Boolean tensor theorem to retain the sparse
exponent even for long entries.
Counting paths already gives simulation algorithms~\cite{meich,openai}.
Even an exact probability for a specified record leaves exponentially
many records. Domain reduction and zonotope compression~\cite{domain,fu}
exploit structure in successive partial products. We require access
only to subset sums on the final records. Our general estimate in
Section~\ref{sec:1} is independent of the counting result.

Concave statistics have a substantial sketching literature~\cite{cohen,multi}.
The integral of truncated masses is a familiar representation.
Entropy can also be estimated with a probability-revealing
conditional sampler~\cite{gjm}. Here the queries are fixed before
we know the distribution, even which records have positive probability.
They are sums over sets with linear-size Boolean descriptions. This
restriction matters for applying the counting theorem. We use
linear-size bounded independence~\cite{bir} and query a random path
of nested sets. The change at each split is small in mean square
even when the final nonzero entries are very sparse.

\section{Measuring the cost of splitting one bucket}\label{sec:1}

A table has one real vector \(v_i\) of length \(D\) per \(b\)-bit string. Query \(\sum_{i\in R}v_i\) for any subset decided by \(O(1+b)\) bounded fan-in gates. Afterward choose a linear form giving \(w_i=L(v_i)\ge0\) on every row. The vectors themselves can have arbitrary signs.

\begin{statementblock}{Theorem}{caps}{A simultaneous estimate from subset sums}

A nonadaptive summary gives simultaneous relative error \(\eta\) for every such form and every \(t>0\) in

\[                 S(t)=\sum_i\min(w_i,t).\]

For \(0<\eta,\delta<1/2\), put \(J=\lceil\log_2(64/\eta)\rceil\). For failure probability at most \(\delta\) the query bound is

\[ O\left((1+b)J^2\eta^{-2}
       [D\log(2/\eta)+\log((b+1)/\delta)]\right).\]

The same bound permits omitting any single row carrying more than half the mass, chosen after the queries. For fixed \(L\) the reported profile is piecewise affine with polynomially many pieces, possibly with jumps. At rational data all pieces are computable in polynomial time in the summary and input bit lengths.

\end{statementblock}

By scaling \(L\) take \(t=1\), writing \(S=S(1)\). If \(J>b\), query all rows. Otherwise hash into \(b+J\) bits with pairwise independence, using \href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol385-itc2026/html/LIPIcs.ITC.2026.8/LIPIcs.ITC.2026.8.html}{Brehm, Ishai and Resch, Theorem 21 and Sections 2.2 and 4.1} with binary field, independence two, padded input and hardwired seed. Independently draw a uniform path down the binary tree of hash prefixes. At level \(m\) the path selects one bucket and \(p=2^{-m}\).

For ordinary estimation put \(c=1\). To support omission also query both classes of an independent fair random affine parity inside each bucket. When given the row to omit, retain only the class opposite it, put \(c=2\) and restrict the target to the other rows. Each desired row is retained in the bucket with probability \(p/c\). Two distinct rows are retained together with probability at most \(p^2/c\).

\subsection{One split}\label{one-split}

Let \(Y_m\) be the retained mass in that bucket capped at one and \(T_m=c\,2^m\mathbb E Y_m\). Replacing \(w_i\) by \(u_i=\min(1,w_i)\) preserves \(Y_m\). The cap of the sum is between the sum and the sum minus the pairwise products, by the union bounds for auxiliary independent events with probabilities \(u_i\). Thus

\[                S-p S^2/2\le T_m\le S.\]

Let \(A_m,B_m\) be the two capped child masses for the same hash and parity. The split gain \(Z_m=A_m+B_m-Y_m\) lies in \([0,1]\) and is at most \(A_mB_m\). The path chooses either child with equal probability conditional on the parent prefix, parity and hash. Hence

\[ T_{m+1}-T_m=c\,2^m\mathbb E Z_m,\qquad
 \mathbb E Z_m^2\le p^2 S^2/c .\]

For the second inequality expand the product of the uncapped child sums of the \(u_i\). No row lies in both. Observing the change in one split avoids the variance of two independent estimates.

\subsection{Choosing the starting level}\label{choosing-the-starting-level}

For each \(0\le m\le b\) average independent trials of the pair

\[ \left(cY_m,\quad W_m=c\,2^m Y_m+
            c\sum_{j=m}^{m+J-1}2^j Z_j\right).\]

The second mean is \(T_{m+J}\). Its standard deviation is at most \((8+2J)S\) at \(m=0\) or when \(pS\ge1/4\). Indeed \(cY_0\le2S\), and in the latter case \(c2^mY_m\le8S\). Each scaled gain has second moment at most \(2S^2\). Apply the triangle inequality in mean square.

Use chunks of \(r=\lceil C(J+4)^2/\eta^2\rceil\) trials. With probability at least \(0.99\) each fixed chunk has first-coordinate error at most \(1/32\) and second-coordinate error at most \(\eta S/4\) where required, by Chebyshev. Take medians over independent chunks as justified below. Choose the largest \(m\) with first median at least \(1/3\), defaulting to zero. If \(S\ge1\), the first level with \(pS\le1\) has \(pS>1/2\). Its first mean is at least \(pS-(pS)^2/2\ge3/8\). The selected level therefore has \(1/4\le pS\le1\). If \(S<1\), the upper bound is automatic and the lower one is needed only for \(m>0\). Return the second median. The bias is at most \(2^{-J}S/2\). Every trial vanishes when \(S=0\).

\subsection{Why every form is covered}\label{why-every-form-is-covered}

At most \(D\) rows can be strict majorities for some admissible form. Otherwise evaluate witnessing forms for \(D+1\) such rows on those rows. The resulting matrix is strictly diagonally dominant of rank at most \(D\). Thus a union bound over omissions costs only a factor \(D+1\), without locating those rows.

For each level use an odd number

\[ h=O(D\log(2/\eta)+\log((b+1)/\delta))\]

of independent chunks with sufficiently large constant. Fix an omission or none. If some form has at least half the chunks bad, an equal fresh sample has at most a quarter bad for that form with conditional probability at least \(0.96\) by Markov. The seeds have finite support, so a witness can be fixed for each first sample.

Condition on the unordered pairs of chunks and swap each pair by an independent coin. The two bad fractions for any fixed pattern differ by at least \(1/4\) with probability at most \(2e^{-h/32}\) by Hoeffding. There are at most \((C'hr(J+1)/D)^{O(D)}\) patterns. First partition the space of forms by all cap thresholds in the paired trials. Inside each face the chunk averages are affine. Treat the two true means and \(S\) as three additional parameters and partition again by the chunk error inequalities and \(pS\ge1/4\). The number of faces of \(n\) hyperplanes in dimension \(d\le n\) is at most \(\sum_{i=0}^d 2^i\binom ni\), by adding a hyperplane and counting new faces and splits on it. This proves the pattern bound including ties. Since \(D\log(h/D)\) is absorbed by any small fixed multiple of \(h\) plus \(O(D)\), the union bound proves the assertion. Use the same trials for all starting levels. One path and its siblings supply every needed bucket with \(O(b+J)\) queries. Only independence across trials was used. This gives the stated cost since \(J\le b\) in the hashing case.

For variable \(t\), apply the rule to \(L/t\) and multiply by \(t\). Break first at the query masses. On each interval the rescaled chunk averages are affine. Subdivide at pairwise crossings and crossings with \(t/3\) for the rescaled first coordinate. This gives the claimed evaluation algorithm including isolated breakpoints.

\section{Entropy even at a point mass}\label{sec:2}

Suppose \(p_i=L(v_i)\) form a probability vector. Also supply \(C=\sum p_i^2\) exactly, for example from the matrix \(\sum v_i v_i^\top\). We show how to retrieve every cost in the output theorem without subtracting two large uncertain quantities. Use \(\eta=\epsilon/32\).

First consider nonnegative concave nondecreasing \(g\) vanishing at zero, constant after some \(a>0\). It has the representation

\[ g(x)=g(0+)\mathbf1_{x>0}+\int_{(0,a]}\min(x,t)\,d\mu(t),
 \quad \mu((u,v])=g'_+(u)-g'_+(v).\]

This follows by integrating the right derivative from zero. Thus any such cost sum has relative error \(\eta\) by integrating the reported profile. For the jump use the limit of the profile divided by \(t\) as \(t\) decreases to zero. For general costs this is a formula. For a piecewise affine profile it suffices to know masses and first moments of \(\mu\) on intervals, including endpoint atoms. Where its mass may diverge at zero the profile is linear through zero.

If \(C\le1/2\) then every mass is at most \(1/\sqrt2\). Set \(a=3/4\). If \(C>1/2\), some row carries more than half the mass since \(C\le\max p_i\). Locate it by querying the total at bit one in each position. Omit this row and take \(a=1/2\). Write \(R\) for the remaining mass, using \(R=1\) if nothing was omitted. The profile at one gives \(R\) to relative error \(\eta\).

On the remaining rows put \(c=f(a)/(1-a)\) and \(g(x)=f(\min(x,a))+c\min(x,a)\). This is nondecreasing and concave by the secant slope from \(a\) to one. Also \(cx\le3 f(x)\) for \(0\le x\le a\) by the chord from zero to \(a\). Estimate the sum of \(g\) and subtract \(c\) times the estimate of \(R\). The error is at most \(7\eta\) times the desired sum over these rows.

If a row was omitted, add \(f(1-\widehat R)\) with \(\widehat R\) clipped to \([0,1/2]\). For \(R>0\), both \(R\) and \(1-R\) change by relative error at most \(\eta\). Concavity and zero endpoint values bound the ratio of the new cost to the old between the ratios of the distances to either endpoint, by interpolation. The identically zero cost and \(R=0\) are exact. Thus even a probability vector arbitrarily near a point mass poses no precision condition on the queries.

For \(f(x)=-x\log x\) with \(0\log0=0\), the curvature has density \(1/t\) up to \(a\) and one computable atom at \(a\). For rational weights a positive mass has an inverse exponential lower bound in the input bit length, including the number of columns and a bit bound on table entries. A nonzero entropy has the same kind of lower bound by \(-\log x\ge1-x\). The affine pieces have polynomial bit size, so polynomially many precision bits suffice to absorb rounding into the remaining error budget. This also holds for a fixed algebraic number field by the field norm. Evaluate logarithms by range reduction to \([1,2]\) and the series for twice the inverse hyperbolic tangent of \((x-1)/(x+1)\). Prescribed piecewise linear costs with rational knots and values require only rational operations on rational inputs. Support uses the jump formula directly, with no normalization required.

\section{Which losses admit a small table of actual records?}\label{sec:3}

Suppose we want to release a weighted sample of records on which a user can simply recompute a statistic. The loss may be chosen after seeing the sample. A single growth condition decides whether this is possible. Even retaining arbitrary bits instead of records does not enlarge the class.

Let \(v_i\in\mathbb R^d\) be rows indexed by \(N=2^b\) strings. Let \(\mathcal G\) be any fixed family of finite nonnegative nondecreasing functions on \([0,\infty)\) vanishing at zero. The targets are

\[                \sum_i g(|v_i^\top x|),
                \quad x\in\mathbb R^d,\quad g\in\mathcal G .\]

We require simultaneous relative error, including exact zeros. No smoothness, continuity at zero or positive rate of increase is assumed.

\textbf{Compression theorem.} The following are equivalent.

\begin{itemize}
\tightlist
\item
  Some finite \(K\ge1\) satisfies \(g(2t)\le K g(t)\) for all \(t>0\) and \(g\in\mathcal G\).
\item
  Every rational table with entries of bit length at most \(B\) has a randomized binary summary of size polynomial in \(b+1,d,B\) that succeeds with probability at least \(2/3\) at error \(1/4\).
\end{itemize}

In the positive case the summary is a weighted subset, working for the entire class with the same \(K\). Choose a positive integer \(k\) with \(4^k\ge K\) and put \(D=d^k\). For accuracy \(0<\eta<1/2\) and failure probability \(\delta<1/2\), it suffices to take

\[ O\left(K^2 D(b+1)^3\eta^{-2}
      [(d+1)(b+1)+\log(1/\delta)]\right)\]

draws. For \(K=4^k\) even a single fixed loss can require \(\Omega_k(d^{k+1})\) bits on binary tables with \(b=O_k(\log d)\). Only polynomially many adaptive queries for subset sums of degree-\(2k\) monomials are needed. Each subset has an \(O(b+1)\) gate description. Computation outside the queries is polynomial in these parameters and the bit lengths of the data and oracle replies for fixed \(k\). For real data the subset existence statement uses exact real weights.

\subsection{How to sample a row without seeing the table}\label{how-to-sample-a-row-without-seeing-the-table}

Set \(a_i=v_i^{\otimes k}\) and \(G_U=\sum_{i\in U}a_i a_i^\top\). For a bucket \(U\) the leverage of row \(i\in U\) is \(\ell_i(U)=a_i^\top G_U^+a_i\), with \(+\) denoting the pseudoinverse. The leverages sum to the rank, at most \(D\). Each dominates \((a_i^\top y)^2/(y^\top G_U y)\) when the denominator is positive, by Cauchy-Schwarz on the range.

Draw \(H=O(b+1+\log(1/\delta))\) independent pairwise independent hash maps into \(b+3\) bits, as in the cap theorem. Use a sufficiently large constant. Fix these maps for the entire sample. One draw selects a uniform map, a uniform prefix length \(0\le m\le b+3\) and a uniform bucket at that length. Return row \(i\) with conditional probability \(\ell_i(U)/D\) and otherwise a null symbol. Thus

\[ q_i=\frac1{H(b+4)D}\sum_{h,m}2^{-m}\ell_i(U_{h,m}(i)),\]

where \(U_{h,m}(i)\) is the prefix bucket containing \(i\).

This probability can be computed \textbf{after} drawing the row. Descend a binary tree of row indices within \(U\). The mass of any subtree \(V\) is \(\operatorname{tr}(G_U^+G_{U\cap V})/D\). Intersecting with a prefix costs only linear size. Query the singleton and then every bucket containing the returned index to compute \(q_i\). The singleton determines the row up to sign by taking one nonzero coordinate root and using mixed monomials. For rational data that root is rational. Matrix ranks, solves and probabilities have polynomial bit length in the replies by minors and common denominators. For rational sampling use a common denominator at each branch. Draw a binary integer below the next power of two and reject overflow. Truncate after logarithmically many attempts in the number of draws and branches divided by \(\delta\), spending at most \(\delta/4\) in failure probability overall.

\subsection{Why these probabilities serve every loss}\label{why-these-probabilities-serve-every-loss}

Fix a nonzero row \(i\). Among forms with \(|v_i^\top x|=1\) let \(S_i\) be the infimum of \(\sum_j\min(1,|v_j^\top x|^{2k})\). Take a witness with cost \(S\le2S_i\). Choose the first \(m\) with \(2^{-m}S\le1/8\). In the bucket containing \(i\) the expected sum of the other capped terms is at most \(1/8\). With probability at least \(3/4\) it is less than \(1/2\). Then none of those terms was capped, so testing leverage with \(y=x^{\otimes k}\) gives at least \(2/3\). By Hoeffding and a union bound over \(N\) witnesses, with probability at least \(1-\delta/4\) at least half the maps work for each row at its chosen level. Since \(2^{-m}>1/(16S)\), on this event

\[ q_i\ge 1/[A S_i],\quad A=100D(b+4).\]

The witnesses are never computed.

For an arbitrary \(x\) put \(u_i=|v_i^\top x|\) and \(S(t)=\sum_i\min(1,(u_i/t)^{2k})\). For each threshold set \(U=\{i:u_i\ge t\}\) with \(t>0\), \(1/q_i\le A S(t)\) on \(U\), by rescaling \(x\) at row \(i\). Weight every nonnull draw by \(1/(M q_i)\) for \(M\) independent draws conditional on the maps. The single-draw variable \(\mathbf1_U(i)/q_i\) (zero outside \(U\)) has mean \(|U|\) and variance at most \(A S(t)|U|\le A S(t)^2\). Bernstein\textquotesingle s inequality therefore gives absolute count error at most \(\alpha S(t)\) except with probability \(2\exp(-cM\alpha^2/A)\). For a fixed threshold set use the infimum of its eligible \(S(t)\) in this argument. There are \(\exp(O((d+1)(b+1)))\) sets by the hyperplanes \(v_i^\top x=\pm t\) in \((x,t)\), including ties. A union bound with \(\alpha=\eta/[2(2+bK)]\) costs the stated sample size with failure at most \(\delta/2\).

Finally sort the distinct positive values of \(u_i\) in increasing order. Write \(g\) on this finite list as the sum of its nonnegative increments times threshold indicators. To charge these increments against \(S(t)\), first separate the terms with \(0<u_i<t/N\). Their total in \(S(t)\) is at most one, so all their increments together cost at most \(g(\max_i u_i)\) before the factor \(\alpha\). For a fixed remaining value \(u>0\), the increments at thresholds up to \(u\) cost at most \(g(u)\). Thresholds in \((2^j u,2^{j+1}u]\) cost at most \(2^{-2kj}K^{j+1}g(u)\le K g(u)\) for each \(0\le j<b\). These cover the remaining thresholds up to \(Nu\). Zero rows cost nothing. Summing gives relative error at most \(\alpha(2+bK)=\eta/2\). If \(4^k\ge2K\), instead sum the geometric series over all \(j\ge0\) without separating small terms. The thresholds up to \(2u\) cost at most \(K g(u)\), and the rest cost at most as much. In this case take \(\alpha=\eta/(4K)\), saving the factor \((b+1)^2\).

Even for rational tables whose subset sums have long denominators, the retained weights need only relative precision \(\eta/4\). On the good event they lie in \([1/M,AN/M]\). Round within that range, permitting failure if a weight exceeds it. This proves the binary size claim independently of reply precision.

\subsection{Why a larger growth class cannot work}\label{why-a-larger-growth-class-cannot-work}

If doubling is unbounded choose \(g,t\) with \(g(t)>10N g(t/2)\). There exist \(N\) sign vectors in \(d=O(b+1)\) dimensions with absolute pairwise inner products at most \(d/2\), by independent signs, Hoeffding and a union bound. Encode a bit per row by keeping its sign vector or setting it to zero. Test bit \(i\) with the corresponding original vector times \(t/d\). If present its term is \(g(t)\). If absent the entire sum is at most \(N g(t/2)\). Thus successful summaries recover the whole string. Fixing public randomness to succeed on at least two thirds of uniform strings shows that at least \(N-O(1)\) bits are necessary, even with unrestricted preprocessing. The test scale is common to all tables and the entries use only \(0,1,-1\).

This lower bound concerns unrestricted tables. It does not prove a running time lower bound for circuit descriptions.

\subsection{The exact dimension exponent}\label{the-exact-dimension-exponent}

For every fixed \(K>1\) put \(p=\log_2 K\), \(P=\max(2,p)\). The optimum worst-case \textbf{number of retained rows} at sufficiently small constant error is \(d^{1+P/2}\) up to logarithmic factors when \(b=O_K(\log d)\) and the table is allowed to have polynomially many rows. The lower bound already holds for one fixed loss. There is also a lower bound of this order in bits against arbitrary summaries. The upper bound in bits must charge for storing the retained rows. It matches up to logs if rows come from a common known polynomial-size dictionary.

Here is a direct way to remove the rounding of \(p/2\) in the upper bound. First make the preceding sample at error \(\eta/4\) and half the failure budget. On that explicit table group positive weights within factors two, using \(O_K(b+1+\log(2d))\) groups by the weight bounds above. We will resample once, keeping the original weights as multipliers. Discard zero rows.

On a group of \(n\) rows compute the same probabilities \(q_i\) with \(k=1\), padding to a power of two, and using explicit rows. For this auxiliary computation take witnesses for the costs

\[            S_i=\inf_{|v_i^\top x|=1}\sum_j\min(1,|v_j^\top x|^P)\]

in this group. At the level chosen as before, with probability at least \(1/2\) the other capped terms sum to less than \(1/2\) and the bucket size is at most \(8n/S_i\). Indeed its expected size is at most \(1+n/(8S_i)\), so Markov and the previous bound suffice. On this event the sum of squares in the bucket at the witness is at most \((8n/S_i)^{1-2/P}(3/2)^{2/P}\) by the power mean inequality. Thus, with at least a quarter of the maps good for each row,

\[               q_i\ge\frac{c S_i^{-2/P} n^{2/P-1}}
                                  {d\log(2n)} .\]

At least half the rows have \(q_i\le2/n\). Give them each a score \(C_P(d\log(2n))^{P/2}/n\), remove them and repeat on the rest. Use fresh maps at each round. Choosing the number of maps by Hoeffding for all rows, groups and the at most \(1+\lceil\log_2 n\rceil\) rounds costs only a logarithmic factor in computation. Allocate a quarter of the original failure budget to these choices.

Each score bounds \(1/S_i\) at its removal. Hence for any threshold \(t\) met by row \(i\), its original weight divided by the \textbf{weighted} capped sum at \(t\) with exponent \(P\) over the whole sample is at most twice its score. Indeed restrict the denominator to the rows still present in that group and rescale at row \(i\). Draw with probabilities proportional to the scores, multiplying each retained weight by the inverse probability divided by the new sample size. The preceding threshold proof now applies with \(A\) twice the sum of scores, replacing cardinalities by weights. To truncate the increment sum use the ratio of total weight to smallest weight in place of \(N\), rounded up to a power of two. Its logarithm is \(O_K(b+1+\log(2d))\). The sum of scores is \(d^{P/2}\) times polynomial factors in \(b+1,\log(2d)\) depending on \(K\). The threshold count costs a further factor \(O(d\log(2M)+\log(1/\delta))\) where \(M\) is the first sample size. With error \(\eta/4\) and the remaining failure budget this gives the claimed exponent at constant confidence and accuracy. Scores can use dyadic upper bounds within a constant factor, precomputed for a fixed rational \(P\), and the same weight rounding and bounded sampling as before. For arbitrary real \(P\) the row bound is existential.

\subsection{A single loss that needs that many rows}\label{a-single-loss-that-needs-that-many-rows}

Use the dyadic rounding

\[             g(t)=K^{\lfloor\log_2 t\rfloor}\quad(t>0),
             \quad g(0)=0 .\]

It lies between \(t^p/K\) and \(t^p\). Put \(a=1-1/K\) and take error \(a/10\). Use a power of two \(q\) with \(2q^2\le d<8q^2\). The first \(q^2\) coordinates select a group. The next \(q^2\) select an address within the group. Put \(r=q^2/8\).

For \(p\ge2\) use the plane over the field of size \(q\) for the first coordinates. Graphs of distinct polynomials of degree below \(h=\lceil p\rceil\) meet in at most \(h-1\) points for \(q>h\). Take \(m=\lfloor (a/100)(q/h)^p\rfloor\) such graphs with incidence vectors \(a_l\). A query targeting group \(l\) uses \(a_l/q\) on the plane. Address coordinates may independently equal zero or \(-1/q\). Thus on rows \((a_l,e_j)\), with \(e_j\) an address vector, the answers before applying \(g\) are \(1\) or \(1-1/q\). On every other group their magnitudes are at most \(h/q\). In particular \(m\) times the maximum off-group loss is at most \(a/100\).

For \(0<p<2\) take \(m=q^2\) distinct coordinate vectors \(a_l\) and use \(a_l\) on the first coordinates. Replace \(1/q\) in the address offsets by \(q^{-c}\) with fixed integer \(c>2/p\). The same off-group bound holds for large \(q\). In both cases the loss on the target group is exactly one or \(1/K\).

There are \(2^{\Omega(r)}\) sets of \(r\) addresses with pairwise intersections at most \(r/3\). Choose one address in each of \(r\) groups of eight. Two random choices match in a binomial number of positions of mean \(r/8\), so a union bound works for a small exponential collection. Encode one such set \(S_l\) per group by including the rows \((a_l,e_j)\) for \(j\in S_l\). Pad with zero rows to the next power of two.

To distinguish two encodings differing at group \(l\), put zero offsets on the first \(S_l\) and negative offsets elsewhere. In the first table the cost is at least \(r\). In the second it is at most \((1-2a/3+a/100)r\). The permitted answers are disjoint. Counting successful encodings requires \(\Omega(mr)\) bits.

Finally fix one table and consider any nonnegative reweighting of its rows. Testing all address coordinates at one and the first coordinates at zero bounds total nonzero-row weight by \((1+a/10)mr\). Testing the selected group with zero offsets bounds its weight by \((1+a/10)(1+a/100)r\). If half its addresses are missing, set the offsets to zero on those missing addresses and negative elsewhere. The true cost is at least \((1-a/2)r\), whereas the weighted answer is at most

\[       (1+a/10)\big[(1-a)(1+a/100)+a/100\big]r
                 <(1-a/10)(1-a/2)r .\]

So more than half the rows of every group must be retained. Here \(mr=\Omega_K(d^{1+P/2})\). The dictionary consists of all graph or coordinate choices paired with addresses and zero.

\subsection{Even a smooth rise can cost a dimension}\label{even-a-smooth-rise-can-cost-a-dimension}

The lower bounds survive for one strictly increasing function, continuous at zero and smooth on \((0,\infty)\). On each interval \([2^j,2^{j+1}]\) replace the jump at \(2^j\) by a rise from \(K^{j-1}\) to \(K^j\) across \([2^j,2^j(1+\delta_j)]\), then stay flat. Take \(\delta_j=\min(1/4,2^j)\). Use the same increasing smooth step in the relative position across each rise, flat to all orders at either end, for instance the normalized integral of \(\exp(-1/[x(1-x)])\) on \((0,1)\). As \(\delta_j\) is nondecreasing, doubling an argument advances no farther through the next rise. Thus the resulting function \(f\) obeys the same doubling bound and \(f(t)\le t^p\).

Fix any \(0<\gamma<1\). Take

\[                   g(t)=(1-\gamma)t^p+\gamma f(t).\]

This strictly increasing loss lies between \((1-\gamma)t^p\) and \(t^p\) and has doubling bound \(K\). Even this arbitrarily small perturbation can force the full dimension exponent. Use the preceding construction with \(a\) replaced throughout by \(a'=\gamma(1-1/K)\), including in the table size and accuracy.

Write \(\Delta\) for the magnitude of the negative address offset. For each \(q\) choose \(j\) so negative that \(\delta_j\le\Delta^2\). Scale every query by \(T=2^j(1+\delta_j)\) and divide costs by \(g(T)\). Now \(T(1-\Delta)\) is on the preceding plateau for large \(q\). Since \(f(T)=K^j\) and \(T^p/K^j\to1\), the normalized lower on-group value tends to \(1-a'\). For large \(q\) it lies between \(1-1.02a'\) and \(1-0.98a'\). Also \(g(T)/T^p\to1\), so \(m\) times the largest normalized off-group value is at most \(0.03a'\). In the coding test the second cost divided by \(r\) is at most \(1-2(0.98)a'/3+0.03a'\). In the missing-address test the upper bound divided by \(r\) is at most \((1+a'/10)[(1-0.98a')(1+0.03a')+0.03a']\), while the true cost divided by \(r\) is at least \(1-0.51a'\). Both separations remain strict at error \(a'/10\). The accuracy here depends on \(\gamma\). A coarser estimate could ignore the perturbation.

At \(K=1\) every loss is constant on the positive half-line. Only support matters. The family of supports has union-chain length at most \(d+1\). Each strict enlargement decreases the dimension of the span of rows outside the union, as witnessed by the new linear form. Thus the set sparsification theorem of Brakensiek, Guruswami and Putterman gives a near-linear row bound at fixed error. The coordinate basis needs \(d\) rows. This endpoint is an existence result from prior work.

\subsection{Reading a circuit sample}\label{reading-a-circuit-sample}

Use the output feature rows constructed below. Products of \(2k\) entries require \(2k\) copies of the probability calculation tied at the same record. For fixed \(K\) the number of paths per product is constant, so neither the wire order nor the time exponent changes. All entries within a column can use one common denominator, hence subset replies have polynomial bit length. Include first moments to return the rows with their true signs. The sample estimates, for instance, every bounded positive power of an absolute difference of two mixtures, up to any fixed maximum order, as well as every clipped version and the number of records where the two disagree. Choose the power, clipping level, mixtures and admissible gate settings after sampling. This sample uses adaptive queries during construction. The nonadaptive summary above still applies without those queries.

\section{Comparing quantum readouts, even after rare postselection}\label{sec:4}

Use \(0<\epsilon,\delta<1/2\). Charge for reading their encodings, or supply dyadic bounds. The imported result is the linear clause density case of \href{https://github.com/openai/math/blob/231fff3d84657fd4e36282e32c099d048bbe6b68/preprints/The-Exponential-Time-Hypothesis-is-False-October-25-2026/build/main_full_version.tex\#L78-L81}{OpenAI, Theorem 1.1}. It gives exact counts of fixed-width CNFs on \(O(s)\) variables with \(O(s)\) clauses within the stated exponential factor in polynomial space. We use its statement, without verifying its proof.

Expand an amplitude in basis paths, recording just the local incoming and outgoing bits at each gate. Connect consecutive uses of a wire directly. These constraints take linear size even for an idle wire crossing many time steps. A path weight is a monomial in a constant list of entries. Count each transition type by a balanced adder tree. There are polynomially many exponent lists. For a probability, use two paths ending in the same \textbf{full} measured string, conjugating the second monomial. Require success and compute the retained record. This sums probabilities over forgotten bits. Matching only the retained bits at this step would create spurious interference.

Let \(u_i\) be the vector of these counts for each classical record \(i\), with a separate block per circuit. Thus every mixture probability \(p_i\) is a linear form in \(u_i\), dividing by the respective success probabilities found by counting all successful paths in pairs. The table for the theorem has rows \(v_i=(u_i,u_i u_i^\top)\). It simultaneously supports \(p_i\) and \((p_i-q_i)^2\) for any two mixtures. Real parts of coefficient vectors suffice.

Four paths give a matrix entry. Match full strings within each probability pair and only records across pairs. Impose the subset circuit on the common record. Every auxiliary gate has a unique extension. The constraints require \(O(s)\) variables and clauses and all counts have \(O(s)\) bits. Pad to at least \(s\) variables fixed by units if necessary. All type counts and all cross matrices have polynomially many entries. The total second moment matrix of the \(u_i\) supplies \(C\) exactly for each mixture. Query bit marginals beforehand as well.

Use the entropy construction on the first block. On the second, integrate the cap profile for \(g(x)=\min(\sqrt{x},1)\) and divide by two. This gives total variation since \(|p_i-q_i|\le1\). The curvature is \(1/(4t^{3/2})\) on \((0,1)\) with an atom of mass \(1/2\) at one. The integrals use square roots at the breakpoints. The total squared difference detects equality exactly.

For entries and mixture weights in a fixed algebraic number field, all linear forms, including conditioning, have polynomial bit costs in the summary and the exact field input. Work in its compositum with its conjugate. Any nonzero row difference has polynomial bit height, so the same rounding argument as for entropy applies with square roots by bisection. These evaluations are polynomial for total variation, entropy, support and explicitly given rational piecewise linear costs. Arbitrary real parameters or general concave costs give formulas only.

\subsection{Removing the bit-length charge from the exponent}\label{removing-the-bit-length-charge-from-the-exponent}

Allow different complex rational entries at every gate, or even polynomials of polynomial degree in a fixed number of common real parameters with complex rational coefficients. Let \(H\) denote the total description length. The same theorem holds with an additional polynomial factor in \(H\) when \(H\) is polynomial in \(s\). All the common parameters and mixture weights may be chosen after counting. Only settings defining valid output laws are used. The cost of evaluating the resulting formulas still depends on the parameter representation.

More generally each unnormalized output weight can be a contraction of a bounded-degree network on \(O(s)\) binary wires with the entries just described, leaving the record bits open. Normalize by summing over records. Tensor products with equality constraints on the records again give all needed monomials of fixed degree in the weights. This includes intermediate measurement and classical control of linear total circuit size. Use two indices per quantum wire for matrix entries, one per classical wire and the matrix of each local linear operation on density matrices as a tensor. Fan-out of a classical bit uses equality gates. The only positivity requirement is on the final weights.

We use the \href{https://github.com/openai/math/blob/231fff3d84657fd4e36282e32c099d048bbe6b68/preprints/The-Exponential-Time-Hypothesis-is-False-October-25-2026/build/quantitative-reduction.tex\#L21-L43}{Boolean tensor contraction theorem of OpenAI}. It permits entries modulo \(2^{P}\) for \(P=O(s)\) and maximum degree at most \(\lceil s^{9/10}\rceil\), given efficient local evaluation. The issue is that clearing denominators may require far more than \(P\) bits. Here is how to keep that precision outside the contraction.

Clear denominators separately at each vertex. Multiply all isolated scalar factors into one entrywise multiplier on any remaining vertex, or evaluate directly if there are no edges. The total degree and coefficient bit lengths stay polynomial in the description length. Every remaining vertex meets a wire, so there are \(O(s)\) vertices. Group the bounded degree vertices in sets of at most \(\lceil\sqrt s\rceil\), using \(O(\sqrt s)\) sets. Keep every original edge index, even within a set, inserting a binary equality vertex on each edge. For given incident bits evaluate the exact product of all entries of a group. This is a polynomial-size polynomial since the number of parameters is fixed. Give the group extra ports selecting

\begin{itemize}
\tightlist
\item
  a monomial exponent vector and a real or imaginary part,
\item
  a binary digit position \(j\) in the magnitude of its integer coefficient, and the signed phase among \(1,i,-1,-i\).
\end{itemize}

The tensor returns one exactly for a set digit with the correct phase, zero otherwise. Its entry is computable in polynomial time. All extra ports together number \(O(\sqrt s\log s)\). Sum the exponent vectors, digit positions and phases (modulo four for phases) by Boolean adders with unique extensions. Fix the three totals in turn over their polynomially many possibilities. All sizes remain linear in wires, with degree \(O(\sqrt s+\log s)\). Subdivide edges once more to ensure bipartiteness. Constant small sizes can be enumerated.

All entries now lie in \(\{0,1\}\). There are at most \(2^{O(s)}\) assignments, so a modulus with one more bit than the wire count gives the exact integer. Multiply each count by two to the total digit position and by the total phase. Summing and restoring denominators recovers every coefficient by distributivity. This argument uses the degree allowance of the imported theorem. It does not provide a polynomial-size expansion in an unbounded number of freely chosen parameters.

For example an event occurring on just the all-zero string of \(s\) fair bits can distinguish two readouts by \(2^{-s}\). Direct samples would typically miss that event. Here the identity of the event need not be supplied. This is a classical output distance for prescribed measurement circuits. It does not optimize over quantum measurements.

\subsection{Every order in a fixed range}\label{every-order-in-a-fixed-range}

The same summary also estimates all Renyi entropies of orders \(0\le q\le 2\) simultaneously. Apply the full second block to \((L,L)\), including every cross term, for \(P_q=\sum_{p_i>0}p_i^q\) by applying the increasing concave function \(x^{q/2}\) capped at one to the squared masses. Use Shannon at one. At zero apply the cost \(\mathbf 1_{x>0}-x\) to estimate support minus one and use \(\log(1+x)\), preserving exact zero for a point mass. For \(0<q<1\), relative error \(\eta\) on \(P_q\) alone would be inadequate near one. Instead estimate \(\sum_i(p_i^q-p_i)=P_q-1\) by the concave cost rule and apply \(\log(1+x)/(1-q)\). Concavity preserves relative accuracy.

Above one, estimate both \(P_q\) and \(1-P_q\), the latter by the concave cost \(x-x^q\). If the first estimate is below \(2/3\), then \(P_q<3/4\), so its logarithm incurs relative error at most \(8\eta\). Otherwise \(P_q>1/2\). Convert the second estimate \(u\) by \(-\log(1-u)\). The derivative on the interval between \(u\) and \(1-P_q\) is at most three and the true answer before division by \(q-1\) is at least \(1-P_q\). A point mass gives zero exactly.

Any fixed integer upper order \(A>2\) works by also counting products of \(A\) probabilities with a common record, using \(2A\) paths. Apply the preceding argument to \(p_i^A\) with exponent \(q/A\). The constants and polynomial degrees depend on \(A\). These are evaluation formulas, without a uniform precision claim for arbitrary real orders.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed
the proofs and comparisons and drafted the text. A second AI reader
examined the estimates and circuit reduction and helped test the
hashing argument. An independent AI reader then checked the
compression theorem, its lower bounds and the circuit reduction.
The imported counting proof has not been audited
here. There has been no external peer review or formal verification. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}